\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={A sharp lower bound for diameters of type-B reduced-word graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\pat}{\operatorname{pat}}
\title{A sharp lower bound for diameters of type-B reduced-word graphs}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 10, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.25059084}\\
\small \href{https://github.com/6/clank-lab/tree/type-b-word-diameter-v1/results/type-b-word-diameter/checks}{Computer checks}}
\begin{document}
\maketitle
\begin{abstract}
For a signed permutation \(w\), let \(G(w)\) be the graph of reduced words joined by braid moves. Reiner and Roichman conjectured that its diameter lies between \(|L_2(w)|/3\) and \(|L_2(w)|\). Here \(L_2(w)\) consists of the codimension-two flats of the type-\(B\) reflection arrangement for which every containing hyperplane separates the fundamental chamber \(C\) from \(wC\). We prove the lower bound in every rank. Their rank-three example attains equality. The upper bound remains open.

Reiner and Roichman showed that the distance between two reduced words is at least the number of flats where their galleries cross the containing hyperplanes in opposite orders. Gaetz and Gao proved the type-\(A\) lower bound \(|L_2(w)|/2\) and a type-\(B\) bound of \(|L_2(w)|/4\) minus half the occurrence counts of two signed patterns. We give four galleries whose crossing orders at each flat depend only on the signed pattern on the coordinates supporting it. Each flat uses at most four coordinates. A finite check shows that three pairs of galleries differ in order on at least \(|L_2(w)|\) flats in total, counting a flat once per pair. Each pair contributes at most the diameter.

This work has not yet been reviewed by experts. The proofs, computations, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
Write \(w=(w_1,\ldots,w_n)\) for the signed permutation in \(B_n\) with \(w_i=w(i)\). It acts on the standard basis by \(w e_i=\operatorname{sgn}(w_i)e_{|w_i|}\). The generator \(s_0\) changes the sign of the first coordinate, and \(s_i\) interchanges coordinates \(i,i+1\) for \(1\leq i<n\). The vertices of \(G(w)\) are the reduced words for \(w\), its shortest expressions in these generators. An edge applies a braid relation, including a commutation \(s_i s_j=s_j s_i\). The Matsumoto--Tits word property \cite{Tits} makes \(G(w)\) connected \cite[Theorem~3.3.1(ii)]{BB}.

The fundamental chamber is \(C=\{0<x_1<\cdots<x_n\}\). The positive roots, the normals to the reflecting hyperplanes \(H_\alpha=\alpha^\perp\), are \(e_j\) and \(e_j\pm e_i\) for \(i<j\). A codimension-two intersection of reflecting hyperplanes is a \emph{flat}. Write \(L_2(w)\) for the flats \(X\) such that every reflecting hyperplane containing \(X\) separates \(C\) from \(wC\).

\begin{theorem}\label{thm:main}
For every \(n\geq 1\) and every \(w\in B_n\),
\[
                  \diam G(w)\ \geq\ \tfrac13 |L_2(w)|.
\]
The constant is sharp.
\end{theorem}

Reiner and Roichman posed this lower bound together with the upper bound \(\diam G(w)\leq |L_2(w)|\) in 2009 \cite[Conjecture~6.9 in v1, Conjecture~5.9 in v4]{RR}. Immediately before the conjecture they give an example that attains the lower bound. For \(w=(-3,-2,-1)\) they list exactly two reduced words, \(010210\) and \(012010\) in generator indices, and three flats \(x_i=0,\ x_j+x_k=0\) with \(\{i,j,k\}=\{1,2,3\}\) \cite[v4, p.~25]{RR}. The words differ by commuting \(s_0\) and \(s_2\), so \(\diam G(w)=1=|L_2(w)|/3\). The upper bound for general signed permutations remains open \cite[Remark~1]{GG}.

Gaetz and Gao proved \(\diam G(w)\geq |L_2(w)|/2\) for ordinary permutations \cite[Theorem~1.1]{GG}. For signed permutations they state the conjectured lower bound as equation~(7) of \cite[\S4.1, p.~9]{GG}. The unnumbered estimate they prove directly below it is
\[
 \tfrac14 |L_2(w)|-\tfrac12 N_{132\bar4}(w)-\tfrac12 N_{\bar1 32\bar4}(w)
       \ \leq\ \diam G(w),
\]
where \(N_p(w)\) counts occurrences of Simion's signed pattern \(p\) in \(w\) \cite[p.~7]{Simion}.

\paragraph{Proof overview.}
Reiner and Roichman's distance bound counts the flats at which two galleries cross the containing hyperplanes in opposite orders. We use Gaetz and Gao's idea of comparing small patterns. For each of our four straight-line galleries, restricting the permutation to the coordinates of a flat preserves its crossing order (Lemma~\ref{lem:compat}). Each flat uses at most four coordinates. In ranks two through four we check that the disagreements of three pairs of galleries, added together, count at least as many flats as there are in \(L_2(w)\). Summing by coordinate support proves the same inequality in every rank. Each pair contributes at most the diameter, giving the factor of three. The first two pairs alone give four disagreements for six flats at \((1,-3,-2)\).

\section{Comparing galleries}
A gallery is a sequence of chambers in which consecutive chambers share a wall. Minimal galleries from \(C\) to \(wC\) correspond bijectively to reduced words of \(w\) \cite[v4, Remark~5.4]{RR}. We identify them and write \(d_{G(w)}(g,h)\) for the distance between two such galleries. A segment from a point of \(C\) to a point of \(wC\) is \emph{generic} if it meets no two distinct reflecting hyperplanes at the same point. It gives a minimal gallery because it crosses each separating hyperplane once and meets no others.

For \(X\in L_2(w)\), the \emph{order of \(g\) at \(X\)} is the order in which \(g\) crosses the hyperplanes containing \(X\). As Reiner and Roichman observe \cite[v4, \S5, pp.~21--22]{RR}, each minimal gallery crosses each separating hyperplane once, and the orders at \(X\) are reverses of one another. Indeed, in the quotient by \(X\) the hyperplanes through \(X\) become lines, and the endpoint chambers project to opposite sectors. The gallery crosses each line once, giving one of the two shortest paths around the origin. Comparing any two distinct lines therefore determines the order.

Write \(D(g,h)\) for the number of flats in \(L_2(w)\) at which the orders differ. Reiner and Roichman's separation bound \cite[v4, Corollary~5.2]{RR} gives
\begin{equation}\label{eq:sep}
                D(g,h)\leq d_{G(w)}(g,h).
\end{equation}
In their argument \cite[v4, Propositions~3.4--3.5]{RR}, a braid move reverses a consecutive block of crossings through one flat. Any other flat shares at most one of these hyperplanes, since two distinct common hyperplanes determine the flat. A move thus changes the order at at most one member of \(L_2(w)\).

\section{Four compatible galleries}
Fix the window \(w\) and set \(u=w^{-1}\). We construct galleries from \(C\) to \(uC\), so that restriction means retaining \emph{positions} in \(w\). For \(0<z<1\) introduce two increasing lists of positive coordinates,
\[
          S_i(z)=z^{n+1-i},\qquad T_i(z)=1-z^i \qquad (1\leq i\leq n).
\]
With \(z\) small, the first list separates magnitudes on successive scales and the second separates their distances from \(1\). These two choices give different crossing orders while preserving comparisons when coordinates are deleted.

Each row of Table~\ref{tab:rules} specifies a segment from \(a\) to \(b\). If the start and end lists are \(U,V\), set
\[
 a_i=U_i(x),\qquad b_i=\operatorname{sgn}(w_i)V_{|w_i|}(y).
\]
Then \(a\in C\) and \(wb=(V_1(y),\ldots,V_n(y))\in C\), so \(b\in uC\). At the endpoint marked first in the table, use the parameter \(64^{-(n+1)}\), and at the other endpoint use \(64^{-1}\). The exponent from the marked endpoint is compared first in the proof below.
\begin{table}[ht]
\centering
\begin{tabular}{cccc}\toprule
Gallery & Start list & End list & Exponent compared first\\ \midrule
\(g_1\) & \(S\) & \(S\) & start\\
\(g_2\) & \(S\) & \(S\) & end\\
\(g_3\) & \(S\) & \(T\) & end\\
\(g_4\) & \(T\) & \(S\) & start\\\bottomrule
\end{tabular}
\caption{Coordinate lists and exponent order for the four galleries.}\label{tab:rules}
\end{table}

For example, the entries in positions \(1,3,4\) of \((3,-1,4,-2)\) are \(3,4,-2\), with signed pattern \((2,3,-1)\). In general, \(\pat_I(w)\) keeps the positions in \(I\) in order and replaces their absolute values by their increasing ranks, preserving all signs. The support of a root is the set of coordinates where it is nonzero.

\begin{lemma}\label{lem:compat}
The segments in Table~\ref{tab:rules} are generic. Let \(I\) be a set of \(r\) positions and \(v=\pat_I(w)\). A positive root \(\alpha\) supported on \(I\) separates \(C\) from \(w^{-1}C\) exactly when the root \(\alpha'\) obtained by renumbering \(I\) increasingly separates the rank-\(r\) fundamental chamber from its image under \(v^{-1}\). For two distinct such separating roots \(\alpha,\beta\), a gallery for \(w\) crosses \(H_\alpha\) before \(H_\beta\) exactly when the same rule with rank-\(r\) parameters crosses \(H_{\alpha'}\) before \(H_{\beta'}\) for \(v\).
\end{lemma}
\begin{proof}
First treat \(x,y\) as independent variables. A separating positive root \(\alpha\) has \(A_\alpha=\alpha\cdot a>0\) and \(B_\alpha=\alpha\cdot b<0\). The crossing time is \(A_\alpha/(A_\alpha-B_\alpha)\). The crossing of \(H_\alpha\) precedes that of \(H_\beta\) precisely when
\[
 A_\alpha B_\beta-A_\beta B_\alpha
   =\sum_{i,j}(\alpha_i\beta_j-\beta_i\alpha_j)a_i(x)b_j(y)>0.
\]
Two distinct positive roots are linearly independent, so their coefficient matrix on the right is nonzero. The coordinate polynomials of each list are linearly independent because each has a distinct nonconstant power, including in \(T\). Signing and permuting a list preserves independence. Extracting coefficients first in \(x\) and then in \(y\) shows that the products \(a_i(x)b_j(y)\) are linearly independent. The displayed polynomial is therefore nonzero.

Each root uses at most two coordinates, each a polynomial with at most two coefficients of absolute value one. The coefficients of a root evaluation have absolute sum at most \(4\), so the integer coefficients of the displayed determinant have absolute sum at most \(32\). Write \(p,q\) for its exponents at the marked and other endpoints, respectively. Both lie between \(0\) and \(n\). Substitution sends the corresponding monomial to \(64^{-((n+1)p+q)}\), and \((n+1)p+q\) strictly orders the pairs \((p,q)\) lexicographically. Let \(k\) be the smallest resulting exponent with a nonzero coefficient. That coefficient has magnitude at least one and the remaining terms have total magnitude at most \(31\cdot64^{-k-1}<64^{-k}\). Thus the leading coefficient determines the sign. No two crossings coincide.

Restriction preserves signs and the order of coordinate magnitudes at each end, hence the signs of all supported roots. To compare the determinants, let \(J=I\) at the start and \(J=\{|w_i|:i\in I\}\) at the end. For \(j\in J\) let \(\rho(j)\) be its increasing rank in \(J\). For an \(S\) list the nonconstant exponents change by \(n+1-j\mapsto r+1-\rho(j)\), and for a \(T\) list by \(j\mapsto\rho(j)\). In either case the map is strictly increasing on the exponents that occur, with \(0\mapsto0\). The independent maps at the two ends preserve every monomial coefficient because no terms merge or split. They also preserve lexicographic order. At rank \(r\) the marked endpoint uses \(64^{-(r+1)}\), so the substituted exponent \((r+1)p'+q'\) again gives that same order. The leading coefficient and thus the crossing comparison are unchanged.
\end{proof}

\section{Summing over coordinate supports}\label{sec:certificate}
Identify a flat \(X\) with its perpendicular plane \(X^\perp\), spanned by the roots of hyperplanes containing \(X\). The support \(I\) of the flat is the union of the coordinate supports of any two independent roots spanning that plane. Every vector in the plane vanishes outside \(I\), and the spanning roots together use every coordinate in \(I\). Since each root uses at most two coordinates, \(2\leq |I|\leq4\).

For fixed \(I\), deleting the zero coordinates identifies each such plane with a plane in \(\mathbb R^{|I|}\) using every coordinate. The inverse inserts zeros outside \(I\). The type-\(B\) roots in the two planes correspond, and Lemma~\ref{lem:compat} preserves separation for each of them. Thus the flats in \(L_2(w^{-1})\) with support \(I\) correspond bijectively to the flats in \(L_2(\pat_I(w)^{-1})\) using every coordinate.

For \(v\in B_r\) write \(m(v)\) for the number of flats in \(L_2(v^{-1})\) whose support is all of \(\{1,\ldots,r\}\). Let \(d_{ij}(v)\) count those among them where \(g_i\) and \(g_j\) give opposite orders. The finite calculation in Appendix~\ref{app:computation} gives
\begin{equation}\label{eq:local}
 d_{14}(v)+d_{23}(v)+d_{34}(v)\ \geq\ m(v)
             \qquad (v\in B_2\cup B_3\cup B_4).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sum \eqref{eq:local} over all \(I\) with \(2\leq|I|\leq4\), taking \(v=\pat_I(w)\). Every flat in \(L_2(u)\), for \(u=w^{-1}\), is counted on its unique support. Its order under each rule for \(v\) agrees with its order under the same rule for \(w\) by Lemma~\ref{lem:compat}. For the four galleries from \(C\) to \(uC\), the sum and \eqref{eq:sep} give
\[
 |L_2(u)|\ \leq\ D(g_1,g_4)+D(g_2,g_3)+D(g_3,g_4)
       \ \leq\ 3\diam G(u).
\]
Reversing reduced words identifies \(G(u)\) with \(G(w)\). Applying \(w\) sends the pair of chambers \((C,uC)\) to \((wC,C)\) and bijects \(L_2(u)\) with \(L_2(w)\). This proves the lower bound. In rank one \(L_2(w)\) is empty. The example in the introduction gives equality in rank three.
\end{proof}

\begin{appendices}
\section{Computational verification}\label{app:computation}
For each rank \(r=2,3,4\), enumerate the \(2^r r!\) signed permutations. To group pairs of positive roots \(\alpha,\beta\) by their span, take the two-by-two minors of the matrix with these rows, divide the resulting vector by its gcd, and choose its sign so the first nonzero entry is positive. This gives one vector per plane. A nonzero \(\alpha\wedge\beta\) determines its plane by \(z\wedge\alpha\wedge\beta=0\), and the normalized vector is the same for every basis of that plane. Grouping all pairs this way recovers every positive root in each plane.

Keep the planes using every coordinate for which all the roots separate. For each gallery compare the exact rational crossing times of two roots in each such plane. Section~2 shows why these two crossings determine the order. Clearing denominators in each endpoint separately multiplies the comparison determinant by a positive number.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}\toprule
Rank & Patterns & \(\sum m\) & \(\sum(d_{14}+d_{23}+d_{34})\) & Equalities with \(m>0\)\\\midrule
2 & 8 & 1 & 3 & 0\\
3 & 48 & 104 & 204 & 3\\
4 & 384 & 1152 & 1848 & 50\\\bottomrule
\end{tabular}
\caption{Counts over all patterns of each rank. The two sums count flats using every coordinate and disagreements over the three pairs, respectively. The last column counts patterns with \(m(v)>0\) and equality in \eqref{eq:local}.}\label{tab:totals}
\end{table}

The program checks \eqref{eq:local} separately for each of the 440 patterns and verifies the totals in Table~\ref{tab:totals}. Without the pair \((g_3,g_4)\), inequality~\eqref{eq:local} fails for \(v=(1,-3,-2)\), where the other two pairs give four disagreements for six flats. The program also reproduces the three flats and the single disagreement in Reiner and Roichman's example. An independent enumeration using polynomial crossing comparisons agrees on all 440 patterns. The \href{https://github.com/6/clank-lab/tree/type-b-word-diameter-v1/results/type-b-word-diameter}{code accompanying the paper} includes \texttt{checks/check\_galleries.py} and reproduction instructions. The calculation takes a few seconds.
\end{appendices}

\end{document}